\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Farrell-Jones Surgery Injectivity Proven for Every Discrete Group Away from Two},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\LL}{\mathsf L}
\newcommand{\LQ}{\mathsf L^{q,\langle-\infty\rangle}}
\newcommand{\Or}{\operatorname{Or}}
\newcommand{\Fin}{\mathrm{Fin}}
\newcommand{\VC}{\mathrm{VCyc}}
\newcommand{\asm}{\mathrm{asmb}}
\newcommand{\id}{\mathrm{id}}
\DeclareMathOperator*{\colim}{colim}
\DeclareMathOperator{\fib}{fib}
\DeclareMathOperator{\im}{im}

\newcommand{\kkg}{\mathrm{KK}^G}

\title[Farrell--Jones Surgery Injectivity Away from Two]{Farrell--Jones Surgery Injectivity Proven for Every Discrete Group Away from Two}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25437534}{December 20, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/NSJYZ.JWSLA}{mathpreprints.org/NSJYZ.JWSLA}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
For every discrete group $G$, the quadratic surgery assembly map from the family
of virtually cyclic subgroups to the $L$-theory of $\Z G$ admits a spectrum
retraction after inverting $2$. Assembly followed by change of scalars to
the real Banach group algebra $\ell^1(G,\R)$ is an equivalence at this
localization. We also prove the completed comparison over the family of
finite subgroups for $\ell^1$ crossed products with arbitrary real or complex
$G$-$C^*$-algebra coefficients. The proof uses Gu's integral Hermitian
transfer; we identify the Bott multiplier, establish the clutching identity
integrally, and keep the entire finite-subgroup diagram through real descent.
In particular, for torsion-free groups we obtain split injectivity on periodic
$L$-homology of $BG$, including odd torsion. The normal invariant of an
orientation-preserving homotopy equivalence of closed connected oriented
aspherical topological manifolds of dimension at least five has $2$-primary
order.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/NSJYZ.JWSLA}{mathpreprints.org/NSJYZ.JWSLA} and \href{https://github.com/david44hello/paper_farrell-jones-surgery-injectivity-away-from-two/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-20, 03:54 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25437534}{doi:10.5281/zenodo.25437534} (latest \href{https://doi.org/10.5281/zenodo.25437533}{25437533}) \textperiodcentered{} \href{https://github.com/david44hello/paper_farrell-jones-surgery-injectivity-away-from-two/tree/v1}{GitHub v1}
\item \textbf{2026-12-20, 11:40 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25448794}{doi:10.5281/zenodo.25448794} \textperiodcentered{} \href{https://github.com/david44hello/paper_farrell-jones-surgery-injectivity-away-from-two/tree/v2}{GitHub v2}
\item \textbf{2026-12-24, 14:00 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25603144}{doi:10.5281/zenodo.25603144} \textperiodcentered{} \href{https://github.com/david44hello/paper_farrell-jones-surgery-injectivity-away-from-two/tree/v3}{GitHub v3}
\item \textbf{2026-12-27, 09:00 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25679946}{doi:10.5281/zenodo.25679946} \textperiodcentered{} \href{https://github.com/david44hello/paper_farrell-jones-surgery-injectivity-away-from-two/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\tiny}Lean source link (when available): \url{https://github.com/david44hello/paper_farrell-jones-surgery-injectivity-away-from-two/tree/main/lean}}
\setcounter{footnote}{2}

\section{The assembly summand}
For torsion-free $G$, the classical Novikov conjecture detects rational
classes in the surgery assembly from $BG$. An element of order three,
for example, is already invisible in the domain of this rational test.
For groups with torsion there is a second issue. Passing from the trivial
subgroup to all finite subgroups can lose odd torsion. We work with the
full Farrell--Jones domain and construct a left inverse there.

Here are the main conclusions.
\begin{itemize}[leftmargin=*]
\item The injectivity part of the $L$-theoretic Farrell--Jones conjecture
over $\Z$ holds away from $2$ for all discrete groups. We exhibit the
assembly summand by completing to absolutely summable real coefficients.
\item The comparison with this completion comes from a coefficient theorem
over the finite subgroups. The proof retains odd torsion throughout
Gu's reduction from Hermitian forms to finite stabilizers.
\item For closed oriented aspherical manifolds we deduce a restriction
on the normal invariant itself, beyond the equality of rational
higher signatures.
\end{itemize}

Write $\LL=L[1/2]$ for projective symmetric $L$-theory with $2$ inverted
on spectra, and $\LQ$ for quadratic $L$-theory with ultimate lower
decoration at the same localization. We use the involution
$g\mapsto g^{-1}$, with complex conjugation on complex scalars.
For a family $\mathcal F$ of subgroups let $\Or_{\mathcal F}(G)$ be the
full subcategory of the orbit category on the $G/H$ with $H\in\mathcal F$.
All colimits of spectra are homotopy colimits. We write
$\mathbf H^G(E_{\mathcal F}G;\mathbf E)$ for the colimit of an orbit
spectrum $\mathbf E$ over this subcategory. This agrees with the
equivariant homology spectrum since the fixed point spaces of the
classifying space for the family are contractible on the family and
empty elsewhere \cite[\S\S5--6]{DL}. The assembly is induced by the
maps to $G/G$. In particular $\LQ_R$ denotes the group ring coefficient
system with values $\LQ(RH)$, using transport categories as below.

\begin{theorem}\label{thm:fj}
For every discrete group $G$ and $R=\Z,\R,\C$, the composite
\[
 \mathbf H^G(E_{\VC}G;\LQ_R)
 \xrightarrow{\ \alpha_{G,R}\ } \LQ(RG)
 \longrightarrow \LL(\ell^1(G,F))
\]
is an equivalence, where $F=\R$ for $R=\Z,\R$ and $F=\C$ for $R=\C$.
The last arrow uses extension of scalars and the localized comparison
of decorations and symmetrization. Consequently $\alpha_{G,R}$ is split
injective as a map of spectra. For torsion-free $G$ this gives in
particular a split injection
\[
  BG_+\wedge\LQ(\Z)\longrightarrow \LQ(\Z G).
\]
\end{theorem}

Let $A$ be a real or complex $G$-$C^*$-algebra, with action $\alpha$.
The algebra $\ell^1(G,A)$ consists of absolutely summable coefficients
with multiplication and adjoint given on terms by
\[
 (a[g])(b[h])=a\alpha_g(b)[gh],\qquad
 (a[g])^*=\alpha_{g^{-1}}(a^*)[g^{-1}].
\]
Write $\mathcal E_A^G$ for the completed transport coefficient system
of Section~\ref{sec:transport}. On a finite stabilizer completion adds no arrows.
At $G/H$ the value of this system is equivalent to
$\LL(\ell^1(H,A))$.
\begin{theorem}\label{thm:banach}
For every discrete group $G$ and every real or complex $G$-$C^*$-algebra
$A$, the completed assembly
\[
 \asm_{G,A}\colon
 \mathbf H^G(E_{\Fin}G;\mathcal E_A^G)
 \longrightarrow \LL(\ell^1(G,A))
\]
is an equivalence. There is no separability or unit assumption.
\end{theorem}
\begin{corollary}\label{cor:normal}
Let $f\colon N\to M$ be an orientation-preserving homotopy equivalence
of closed connected oriented aspherical topological $n$-manifolds,
$n\ge5$. Its normal invariant has $2$-primary order for the additive
surgery group structure, equivalently in the $1$-connective quadratic
$L$-homology of $M$.
\end{corollary}

\paragraph{Relation to prior work.}
In his December 19, 2026 revision \cite[Theorems~1.1--1.3]{Gu}, Gu proves
the Novikov conjecture through a rational computation of projective
$L$-theory of $\ell^1(G,\C)$. Our analytic input is his stronger
construction \cite[Theorem~1.4]{Gu} in that same revision, whose output
is an integral Witt identity (replacing the transfer used in his earlier
version). We follow his Sections~2 and~3 closely, detailing the changes
needed for $1/2$-localization, arbitrary coefficients, and the full
assembly source. In particular, we compute the Bott multiplier away from
$2$ and give an integral proof (Lemma~\ref{lem:clutching}) of the class
identity underlying \cite[Lemma~3.2]{Gu}, which is stated rationally.
Land and Nikolaus \cite[Theorem~5.6 and Corollary~5.7]{LN} compare
surgery with real Baum--Connes assembly away from two. Their implication
from analytic injectivity uses a hypothesis on a $C^*$-completion.
The intermediate $\ell^1$-algebra lets us work directly in $L$-theory.
No injectivity of a map into the reduced completion is needed.
Theorem~\ref{thm:fj} makes no claim of surjectivity onto the algebraic
group ring (leaving open the possible kernel of completion on the
algebraic target) and makes no assertion at the prime two.

\section{The localization used in the proof}
\label{sec:prelim}

The next two lemmas are the away-from-two versions of
\cite[Lemmas~2.1 and~2.2]{Gu}. We specify the localization because
neither rational vanishing nor a calculation with a Chern character
would suffice.

For a Banach $*$-algebra $B$ over $F=\R$ or $\C$ we require a continuous
involution, conjugate linear in the complex case. We use an additional
scalar unit even for unital algebras, writing $B^+=B\oplus F$ with
augmentation to $F$. For possibly nonunital algebras use
\[
 L(B)=\fib\big(L(B^+)\longrightarrow L(F)\big).
\]
For unital $B$ the product decomposition $B^+\cong B\times F$ recovers
ordinary projective theory. This convention agrees with unitizing
over $\Z[1/2]$ by the split pullback of unitizations
\cite[\S2]{LNS}, \cite[Corollary~4.3]{LN}.
For unital rings here $L_0$ is the Witt group of nonsingular Hermitian
forms on finite projectives. We use the four-periodic theory.

\begin{lemma}\label{lem:banach}
On these Banach algebras, $\LL$ is homotopy invariant, takes extensions
by closed ideals to fiber sequences, and inverts matrix corners. For a
directed family of closed $*$-subalgebras $B_i$ with dense union in $B$,
\[
 \colim_i\LL(B_i)\simeq\LL(B).
\]
In particular $\LL$ preserves $c_0$ sums, with coproducts on the spectrum
side, and $\LL(C_0(\R,B))\simeq\Omega\LL(B)$.
\end{lemma}

\begin{proof}
The realization on continuous simplices computes $L$ by
\cite[Proposition~3.2]{LNS}, giving homotopy invariance. For a
surjection $B\to D$ with kernel $I$, the pullback of $B^+\to D^+$
along $F\to D^+$ is $I^+$. The excision defect in
\cite[Theorem~4.2]{LN} is the $C_2$-Tate construction on a single
Eilenberg--Mac Lane spectrum. Its homotopy groups are killed by $2$,
so the square becomes cartesian after localization.
Taking the fibers over $F$ proves the assertion. The same argument
applies to a pullback along any surjection \cite[Corollary~4.5]{LN}.
Apply excision to the augmentation and to its matrix amplification.
Morita invariance for the two unital terms then gives corner invariance
for the ideal. For the unital terms the corner map is the usual
equivalence on projectives with duality, given by the first diagonal
matrix unit. The contractible cone $C_0([0,1),B)$ evaluated at zero
gives the loop formula.

We recall the continuity argument to include torsion. First work in
unital algebras with common unit, as for $B_i^+\subset B^+$.
A form on a projective $P$ embeds as a nonsingular summand in the
hyperbolic form on $P\oplus P^*$ by $x\mapsto (x,bx/2)$, where $b$
is the adjoint isomorphism of the form. Adding a hyperbolic complement
realizes it by a self-adjoint idempotent in a constant hyperbolic
matrix pairing. Denote its adjoint operation by $\sharp$.
Approximate the idempotent in a stage, symmetrize and apply
\[
 x\longmapsto \tfrac12+(x-\tfrac12)\big(1+4(x^2-x)\big)^{-1/2}.
\]
The convergent binomial series gives a nearby self-adjoint idempotent
in that stage. For close projections $p,q$ in the same pairing,
$w=qp+(1-q)(1-p)$ intertwines them and is close to $1$. The isometry
$w(w^\sharp w)^{-1/2}$ identifies their forms. This proves surjectivity
in degree zero.

For injectivity, an equality of Witt classes is witnessed by an
isometry after adding hyperbolic forms. Indeed a common auxiliary
summand in a group completion can be doubled with its negative.
Approximate the auxiliary projectives by the same idempotent correction
without symmetrization. Nearby idempotents are conjugate by the above
intertwiner. With the resulting hyperbolic forms identified, approximate
the isometry in its rectangular corner. For an approximation $v$ close
enough, $v^\sharp v$ and $vv^\sharp$ are invertible in their corners by
Neumann series, and $v(v^\sharp v)^{-1/2}$ is the required isometry
there. All approximations take place in a common stage with the inherited
matrix norms. Thus continuity holds already for integral Witt groups.
Pass to split augmentation kernels and localize. Finite sums of compactly
supported scalar functions times coefficients from the union are dense
in each iterated suspension. The loop formula and periodicity give the
result in all degrees. Finite partial sums give the assertion for $c_0$
sums.
\end{proof}

\begin{lemma}\label{lem:kk}
For $G$ countable discrete and $A$ a separable complex $G$-$C^*$-algebra
the functors $A\mapsto\LL_j(\ell^1(G,A))$, $j\in\Z$, extend to
homological functors on $\kkg$ preserving countable sums. In particular
pointwise evaluation induces
\[
 \LL(\ell^1(G,C_0(\R,A)))\simeq
 \LL(C_0(\R,\ell^1(G,A)))\simeq\Omega\LL(\ell^1(G,A)).
\]
\end{lemma}

\begin{proof}
Crossed products here preserve short exact sequences. Lift each nonzero
coefficient in the quotient with norm at most twice its norm. A
point-norm homotopy induces a point-norm homotopy by absolute
summability. Finite partial sums of coefficient summands give a dense
union for a $c_0$ sum. Lemma~\ref{lem:banach} applies in each case.

For a nonzero separable unitary representation $\lambda$ on $V$,
untwist the action $\operatorname{Ad}\lambda\otimes\alpha$ on
$\mathcal K(V)\otimes A$ to $\id\otimes\alpha$ by the isometric crossed
product isomorphism
\[
             a[g]\longmapsto a(\lambda_g\otimes1)[g].
\]
This formula respects inclusions as orthogonal summands. In the untwisted
algebras, finite matrix corners have dense union. Thus such inclusions
give equivalences by Lemma~\ref{lem:banach}. These are the stability
maps of \cite[\S6]{Mey}. Additivity, split exactness, homotopy
invariance and stability now give the extension by
\cite[Theorem~6.6]{Mey}.

For clarity, the comparison with the ordinary path cone is a comparison
after applying $\LL$. Pointwise evaluation into continuous paths gives
a map from the crossed product of the coefficient cone to the cone of
the crossed product. On the evaluation quotients it is the identity,
and the two cones are contractible. Excision gives the asserted
suspension equivalence. For an equivariant map $A\to D$ its mapping
cone is the pullback of $C_0([0,1),D)\to D$ along that map. Its crossed
product is the corresponding pullback before the path comparison,
since the coefficient relations hold at every group element. Excision
identifies its image with the homotopy fiber. This gives exactness on
mapping cone triangles and hence on distinguished triangles
\cite[\S2]{MN}.
\end{proof}

\section{Hermitian transfer with odd torsion}\label{sec:transfer}

\begin{proposition}\label{prop:vanish}
Let $G$ be a finitely generated discrete group and $A$ a separable complex
$G$-$C^*$-algebra. If $\LL(\ell^1(H,A))\simeq 0$ for every finite subgroup
$H\le G$, then $\LL(\ell^1(G,A))\simeq 0$.
\end{proposition}

We use Gu's Hermitian transfer \cite[Theorem~1.4]{Gu}. Its factor of two
is an equality in the integral Witt group. We first compute the precise
Bott multiplier, then check the integral class in Gu's construction of
the cutoffs \cite[Lemma~3.2]{Gu}, whose statement gives a rational identity.

\subsection{The Bott multiplier}
Write $\beta$ for a Hermitian line of degree one on the based sphere
$S^2$ minus the trivial positive line. For a unital complex Banach
$*$-algebra $B$ with continuous involution, exterior product induces
\begin{equation}\label{eq:transfer-bott}
  \beta\boxtimes - \ \colon\ \LL_0(B)
   \xrightarrow{\ \cong\ } \widetilde{\LL}_0(C(S^2,B)).
\end{equation}
Here the tilde denotes the kernel of evaluation at the base point.
Indeed the symmetric $L$-theory product
\cite[Proposition~2.6]{LN}, \cite[\S2.2]{LNS} followed by pointwise
multiplication gives a natural pairing for compact $X$
\[
   \LL(C(X,\C))\wedge\LL(B)\longrightarrow \LL(C(X,B)).
\]
By Lemma~\ref{lem:banach}, passage to the reduced summand for $X=S^2$
identifies this pairing with the double loop of the scalar action,
using $(\Omega^2 E)\wedge F\simeq\Omega^2(E\wedge F)$.
In detail, the two hemisphere restriction maps onto the equator are
surjective and yield a homotopy pullback after applying $\LL$.
The reduced spectra of the based disks vanish, so the reduced spectrum
of the sphere is the loop of that of the equator. Iterate from $S^0$,
using exactness of smash product at both steps.

The comparison of Land and Nikolaus on complex $C^*$-algebras
\cite[Theorem~2.8, Lemmas~4.8--4.9 and Corollary~5.1]{LN}
sends a projection in degree zero to its image with the positive form.
It commutes with the hemisphere identifications after inverting two,
so $\beta$ corresponds in $\pi_2\LL(\C)$ to $\pm 2b$, where
$\pi_*L(\C)=\Z[b,b^{-1}]$ and $|b|=2$. The sign depends on orientation.
This proves \eqref{eq:transfer-bott} since $\pm 2b$ is a unit.
Only scalar $C^*$-algebras were used for the comparison.
On a product of spheres write $\rho$ for the product of the commuting
operators that subtract the pullback of the value at the base point in
one coordinate. Successive applications of \eqref{eq:transfer-bott}
show that exterior multiplication by $\beta^{\boxtimes m}$ is injective
with image the $\rho$-summand.

\subsection{The integral clutching calculation}
Put $I=\ell^1(G,A)$ and $B=I^+=I\oplus\C$ with scalar section $\iota$
and augmentation $\epsilon$. We adjoin a unit even to a unital $I$.
Write $[p,J]$ for the class of the form $J$ on the image of a
self-adjoint idempotent $p$ for this pairing.
For a nonsingular Hermitian form $q$ on a finitely generated projective
right $B$-module, take the matrices $w_n$ of \cite[Theorem~1.4]{Gu}.
We recall the data used below. Block indices $i$ have positions $z_i$,
probability measures on $G$ supported on at most $m$ points, where
$m$ is independent of $n$. The scalar self-adjoint unitary $J$ pairs
only equal positions. With $v^\sharp=Jv^*J$ we have $w_n^\sharp=w_n$ and
\[
   \sup_{(w_n)_{ik}(g)\ne 0}\|z_i-gz_k\|_1\longrightarrow 0,\qquad
   \|w_n\|\le e^{O(n)},\qquad
   \|w_n^2-w_n\|\le e^{-\omega(n)}.
\]
The supremum is called propagation, with scalar entries assigned to the
identity of $G$. We use the submultiplicative norm of \cite[(1.4)]{Gu},
in which scalar diagonal cutoffs of modulus at most one are contractions.
For a fixed number of copies one may use the row-sum matrix norm
on the copies, with adjoints bounded by a fixed factor. Superexponentially small errors remain so after multiplication
by any fixed polynomial in $e^{O(n)}$.
For small idempotent error write
\[
   P(v)=\tfrac12+(v-\tfrac12)\big(1+4(v^2-v)\big)^{-1/2}
\]
using the convergent binomial series. The transfer gives a scalar
projection $E_0$ with
\begin{equation}\label{eq:transfer-input}
   [P(w_n),J]-[E_0,J]=2[q]\quad\text{in }L_0(B)
\end{equation}
for large $n$ \cite[(1.7), Proposition~6.4 and the proof of Theorem~1.4]{Gu}.

Let $z(j)$ be the $j$th largest mass, padded with zeros, and put
$\Delta_j(z)=j(z(j)-z(j+1))$, $1\le j\le m$.
Choose $S_j(z)$ to be the set of the $j$ largest atoms with fixed
tie-breaking, using all of $G$ if $j>|G|$. The gaps sum to one and
are translation invariant and $2j$-Lipschitz. If
$\Delta_j(z)>2j\|z-gz'\|_1$, then $S_j(z)=gS_j(z')$ by the strict
gap at rank $j$.

Set $\delta=1/(20m)$ and $\Sigma=(S^2)^m$, with finite coordinates
$(\xi_j,t_j)\in\R^2$ on each sphere and base point $\infty$.
Let $Y$ consist of the points with at least one infinite coordinate
and the finite points where all $t_j\le 6\delta$.

\begin{lemma}[Integral clutching calculation]\label{lem:clutching}
For sufficiently large $n$, there exist a self-adjoint projection $p$
over $C(\Sigma,B)$ for a scalar pairing $J'$ on copies of the original
module (with copies inheriting positions), scalar on $Y$, such that at
finite points
\begin{equation}\label{eq:transfer-support}
   p_{ik}(g)\ne 0,\quad t_j\ge 6\delta
       \quad\Longrightarrow\quad S_j(z_i)=gS_j(z_k),
\end{equation}
and whose class satisfies the integral identity
\begin{equation}\label{eq:transfer-integral}
   \rho[p,J']=\beta^{\boxtimes m}\boxtimes [P(w_n),J]
     \quad\text{in }L_0(C(\Sigma,B)),
\end{equation}
where we choose the clutching orientation to define the degree-one line $\beta$.
\end{lemma}

\begin{proof}
We give the verification following \cite[\S3]{Gu}.
Choose a winding-one loop $u\colon\R\to S^1$ equal to $1$ off a compact
set and continuous functions $\chi,\eta\colon\R\to[0,1]$ with
\[
   \chi|_{(-\infty,-\delta]}=1,\qquad \chi|_{[\delta,\infty)}=0,\qquad
   \eta|_{[-2\delta,2\delta]}=1,\qquad \eta=0\ \text{for }|t|\ge3\delta .
\]
Start at $v=w_n$. At step $j$ and for a common parameter
$\lambda\in[0,1]$, form diagonal matrices $D_\chi,D_\eta$ by evaluating
the functions at $t_j-\lambda\Delta_j(z_i)$ in row $i$.
They commute with the current pairing $J$. With $a=1+D_\chi v(u(\xi_j)-1)$
and $r=1-a^\sharp a$, form Gu's column
\[
   W=\begin{pmatrix}r\\ ar/2\\ a(1+r/2)\end{pmatrix},\qquad
   F=WW^\sharp,\qquad v'=e_3+D_\eta(F-e_3)D_\eta .
\]
The new pairing is $\operatorname{diag}(J,-J,J)$, used on the target
when taking the adjoint of $W$, and $e_3$ projects onto the last copy.
Indeed $W^\sharp W=r^2+(1-r)(1+r)=1$, so $F$ is a projection.
The update $v'$ is self-adjoint for the new pairing, equals $e_3$ near
infinity in this sphere and has propagation at most six times that of
$v$, by the degree of the formula and subadditivity along products.

For clarity, the homotopy needed here uses uniform norm estimates.
All intermediate matrices have at most exponential growth since $m$ is
fixed. On a row with $(D_\eta)_{ii}\ne 1$, the argument of $\chi$ has
absolute value at least $2\delta$. Along each contributing product of
at most six factors it changes by at most $12j$ times the propagation
of $v$, less than $\delta$ for large $n$. Thus on that row one may
replace $D_\chi$ throughout $F$ by $0$ or throughout by $1$. The same
holds for columns. In the first case $F=e_3$. In the second,
\[
  1-a^\sharp a=1-aa^\sharp=-|u(\xi_j)-1|^2(v^2-v).
\]
Every block of $F-e_3$ is then a sum of products containing this defect, as the last
diagonal block of $F$ is $(1-s)(1+s/2)^2$ with $s=1-aa^\sharp$.
Applying these two replacements by diagonal row and column projections to
\[
  F-v'=(1-D_\eta)(F-e_3)+D_\eta(F-e_3)(1-D_\eta)
\]
shows inductively that $F-v'$ and $(v')^2-v'$ are superexponentially
small. Correct only after the last step, obtaining a continuous path
of projections. At $\lambda=1$ call the result $p$ with pairing $J'$.

Before correction at $\lambda=1$, a zero entry of $D_\eta$ splits off
the corresponding index with a scalar diagonal block, a property preserved
by all further steps. Any remaining nonscalar entry, or scalar entry
between distinct original indices, requires
$|t_j-\Delta_j(z_i)|<3\delta$ at both endpoints for every $j$.
This gives scalar values on $Y$, since some gap is at least $20\delta$
at each index. It gives \eqref{eq:transfer-support} by the gap criterion
once the final propagation is less than $\delta/m$. These properties
are preserved by correction since at each point the matching conditions
define a closed unital subalgebra. The pairing also satisfies the matching
conditions.

At $\lambda=0$, one may replace the initial $w_n$ by $P(w_n)$ through
the straight segment. Indeed the series bounds their difference by
$e^{-\omega(n)}$ and the cutoff estimates now use constant centers, so
no propagation bound is needed. The corrected outputs give a homotopy,
preserving the integral Witt class. Equivalently, sufficiently close
orthogonal idempotents for a fixed pairing have isometric images by
inverse square root correction of the restriction of one to the other.

For exact input $v$ at each step with $\lambda=0$ there is no cutoff
error. Put $U=1+v(u(\xi_j)-1)$. On the two closed half-planes
$t_j\ge0$ and $t_j\le0$, respectively, the isometric frames $W$ and
$WU^{-1}$ for $\im F$ extend over infinity by the third coordinate
inclusion. In fact $W$ is that inclusion for $t_j\ge\delta$, and for
$t_j\le-\delta$ it is that inclusion composed with $U$. Both formulas
agree with the constant frame for large $|\xi_j|$.
The transition is scalar clutching by $u$ on $\im v$ and the identity
on its orthogonal complement. Consequently the resulting Hermitian module
is the orthogonal sum of the line tensored with $\im v$ and the constant
extension in this sphere of the complement. This identification works
over the entire parameter space from the preceding steps. Subtracting
the value at infinity gives exactly $\beta\boxtimes[v,J]$ in the Witt
group. Iterating and reducing in all coordinates proves
\eqref{eq:transfer-integral}.
\end{proof}

\subsection{Finite stabilizers}
\begin{proof}[Proof of Proposition~\ref{prop:vanish}]
Take $p$ and $J'$ from Lemma~\ref{lem:clutching}, and let $N$ be the
final matrix size. Inside $C(\Sigma,M_N(B))$ take the closed unital
$*$-algebra $D$ of functions scalar on $Y$ and satisfying
\eqref{eq:transfer-support} at all finite points. Here scalar means
with entries in $\iota\C$. The involution on the algebra is ordinary
conjugate transpose. Both $p$ and $J'$ belong to $D$. Augmentation
splits $D$ over its scalar subalgebra with kernel
$D_I=D\cap C(\Sigma,M_N(I))$.

We claim $\LL(D_I)\simeq0$. Present each sphere as a square with
boundary collapsed, by compactifying both real coordinates to closed
intervals and identifying the boundary to one point. Subdivision at
$t_j=6\delta$ gives a finite product cell structure with $Y$ a subcomplex.
On an open cell outside $Y$ the active ranks $j$ with $t_j\ge6\delta$
form a fixed nonempty set. Label each index by the tuple of its $S_j(z_i)$
at those ranks. Tuples in different $G$-orbits have zero entries between
them. In one orbit write the tuples as $s_i T$ with $s_i\in G$ and put
$H=\operatorname{Stab}_G(T)$. This is finite since a translate of any
one element of a nonempty finite set in $T$ determines the translating
group element. The allowed supports are precisely $s_i Hs_k^{-1}$.
Entrywise translation $a_{ik}\mapsto [s_i]^{-1}a_{ik}[s_k]$ by crossed
product multipliers identifies this block as a Banach $*$-algebra with
a matrix algebra over $\ell^1(H,A)$. Thus the allowed value algebra on
each such cell has vanishing $\LL$.

Restriction to successive skeleta is surjective. Boundary values lie in
the cell's allowed algebra since a face can only add matching conditions
or require zero. On each characteristic disk extend the boundary function
radially, multiplying by the radius. Use zero for cells in $Y$. The
kernel at each stage is a finite sum of functions vanishing at infinity
on open cells with values in the respective allowed algebras. Hence
Lemma~\ref{lem:banach} proves the claim by suspension and excision.

It follows that scalar projection $\iota\epsilon$ induces the identity on
$\LL_0(D)$. Apply this to the form with pairing $J'$ on $pD$ and extend
to the ambient matrix algebra. Under Morita equivalence its class becomes
$[p,J']$. Applying $\rho$ and \eqref{eq:transfer-integral}, then
\eqref{eq:transfer-input} with $E_0$ scalar, gives
\[
  0=\beta^{\boxtimes m}\boxtimes(1-(\iota\epsilon)_*)[P(w_n),J]
    =2\beta^{\boxtimes m}\boxtimes(1-(\iota\epsilon)_*)[q].
\]
By \eqref{eq:transfer-bott} we obtain $[q]=(\iota\epsilon)_*[q]$
in $\LL_0(B)$. These classes span over $\Z[1/2]$, proving
$\LL_0(I)=0$. For $r\ge0$, the coefficient algebra $C_0(\R^r,A)$
satisfies the same finite subgroup hypothesis by Lemma~\ref{lem:kk}.
Applying the degree-zero result to it gives $\LL_r(I)=0$ by that
lemma. Four-periodicity gives the remaining degrees.
\end{proof}

\section{Assembly with coefficients}
\label{sec:transport}

\subsection{The transport diagram}
For a $G$-set $S$ and unital $G$-Banach $*$-algebra $R$ over $F$
let $\mathcal T_R^G(S)$ have objects $s\in S$ and arrows
\[
 \mathcal T_R^G(S)(s,t)=\ell^1(\{g\in G:gs=t\},R).
\]
Products and adjoints are those of the crossed product. A $G$-map
acts on objects and keeps the arrow coefficients. This convention
allows distinct objects to have the same image, even though a map
on matrices obtained by identifying their indices need not preserve
products. Use additive idempotent completion with conjugate-transpose
duality in taking $L$-theory. Define
\[
 \mathcal E_A^G(S)=\fib\left(
 \LL(\mathcal T_{A^+}^G(S))\longrightarrow
 \LL(\mathcal T_F^G(S))\right).
\]
For unital $A$ this is naturally the $A$ summand under the splitting
of $A^+$. For group rings the analogous transport construction uses
finite arrow sums, with the group ring involution and the specified
decoration. This is the orbit model of \cite[\S2]{DL}.

Every object of $G/H$ is unitarily isomorphic to $H$. Including the
full subcategory on $H$ and applying excision to the augmentation gives
\begin{equation}\label{eq:orbit}
 \mathcal E_A^G(G/H)\simeq\LL(\ell^1(H,A)).
\end{equation}
This identification is natural in $A$. We use the actual transport
functors for maps between orbits. Disjoint unions of orbits go to
coproducts since the completed additive category uses finite sums of
objects and all complexes, structures and cobordisms use finitely many
such objects. Thus it suffices to take the filtered colimit over
finite unions, where the assertion is the finite product formula.

\subsection{Induction from a finite subgroup}
We give the induction step of \cite[Proposition~2.3]{Gu} at our
localization. In particular there is no transfer divided by a
stabilizer order.

\begin{lemma}\label{lem:ind}
Let $G$ be countable, $H\le G$ finite, and $B$ a separable complex
$H$-$C^*$-algebra. The map $\asm_{G,\operatorname{Ind}_H^G B}$
is an equivalence.
\end{lemma}

\begin{proof}
Write $A=\operatorname{Ind}_H^G B$, consisting of functions $f\colon G\to B$
with $f(uh)=h^{-1}f(u)$ and norm vanishing at infinity on $G/H$.
The action is by left translation. Extension from $H$ by zero, with
value at $1$ equal to the given coefficient, gives an $H$-equivariant
map $B\to A$. Its unital extension and the inclusion on arrows give,
for any orbit $S$ of $G$, a natural map
\[
 \mathcal E_B^H(\operatorname{Res}^G_H S)\longrightarrow
 \mathcal E_A^G(S).
\]

To check it, first restrict either transport category to a finite set
of objects. The endomorphism ring of their sum computes the theory of
this full subcategory after additive idempotent completion. The scalar
augmentation fiber computes the theory of the ideal with entries in
the original coefficients by excision. Enlarging the finite set
acts by a corner inclusion on ideals. This follows by viewing the
old sum as a summand of the new one. To check the unit convention,
let $f$ be a corner inclusion between unital algebras and set $e=f(1)$.
In product coordinates the map of extra unitizations sends
$(x,t)$ to $(f(x)+t(1-e),t)$. The complementary term factors through
the scalar quotient, leaving the ordinary corner functor on the
augmentation fiber. This is compatible with the corresponding square
of scalar quotients. The coefficient map on the ideals is extension
by zero. No equivalence is asserted for arbitrary enlargements, which
may introduce new components.

On the $G$ side, resolve the value of each coefficient at the target
of an arrow into its coset coordinates. The resulting indices are
$(s,uH)$, and an arrow $g$ goes to $(gs,guH)$. A finite collection
of these indices gives a closed subalgebra by allowing just arrows
whose two expanded endpoints are in the collection. There are at most
$|H|$ arrows per pair of expanded indices. For fixed original objects
the union is dense: first approximate in the $\ell^1$ norm by retaining
finitely many $g$, then truncate each coefficient in the $c_0$ norm
over the cosets, retaining both endpoints of the resulting arrows.
Lemma~\ref{lem:banach} and passage over the original finite sets
therefore compute the right hand side by these finite algebras.

After passage over the original finite object sets we may use all
finite $P\subset S\times G/H$. The inclusion on ideals picks out the
indices $(s,H)$. Require that in every component met by $P$ at least
one such index belongs to $P$. This is a cofinal enlargement: given
$(s,uH)$ we can add $(u^{-1}s,H)$, enlarging the original object set
if needed. The functor $P\mapsto\{s:(s,H)\in P\}$ is also final for
the source colimit. Families containing any prescribed finite list of
these indices are nonempty and directed by union.

In each component choose a base $(s_0,H)$ and arrows $g_i$ from it to
the indices $i$ of that component in $P$. An arrow $g$ from $k$ to $i$
with target coefficient $a$ becomes the $(i,k)$ entry
\[
        a(g_i)[g_i^{-1}gg_k]\quad\text{over}\quad
        \ell^1(\operatorname{Stab}_H(s_0),B).
\]
The equivariance $a(g_i h)=h^{-1}a(g_i)$ gives the crossed product
multiplication and adjoint. Values at $g_i$ determine the corresponding
coset coordinates freely, and there are only finitely many entries and
arrows, so this is a Banach $*$-algebra isomorphism onto a matrix
block. It requires no unit in $B$. The source selects a nonempty
matrix corner in every block. Lemma~\ref{lem:banach} proves the
equivalence there. Taking colimits gives the assertion on $S$,
including $G/G$. The choices of arrows test these maps at finite
stages and do not enter the natural map of diagrams.

On finite-stabilizer orbits the left diagram is the left Kan extension
along $T\mapsto G\times_H T$ from $\Or(H)$. Indeed, by adjunction the
indexing category at $S$ consists of maps of $H$-orbits to
$\operatorname{Res}^G_H S$. Each component has the inclusion of its
image orbit as terminal object. The coproduct formula identifies
the resulting colimit with the displayed left side. Its colimit over
$\Or_{\Fin}(G)$ is thus the colimit over $\Or(H)$, whose terminal
object is $H/H$. The comparison at $G/G$ now proves the lemma.
\end{proof}

\begin{proposition}\label{prop:countable}
Theorem~\ref{thm:banach} holds for countable discrete $G$ and
separable complex $A$.
\end{proposition}

\begin{proof}
Put $D(A)=\operatorname{cofib}(\asm_{G,A})$. We apply the argument of
\cite[\S2.2]{Gu} to the coefficient $A$ itself. On each orbit, including
the terminal one, \eqref{eq:orbit} gives homotopy invariance, stability,
exactness and countable-sum preservation as in Lemma~\ref{lem:kk},
using the restricted action. These properties are tested objectwise
on the diagrams: for example, for homotopy invariance the constant-path
inclusion induces an equivalence at every orbit, so the two evaluations
give the same map after passage to colimits. For a mapping cone apply the whole diagram
to the pullback of the path cone along the given homomorphism.
The resulting square is homotopy cartesian at every orbit by
Lemma~\ref{lem:kk}, and the path cone term vanishes at every orbit.
Colimits and cofibers in spectra preserve these pullbacks. Thus $D$
takes the mapping cone to the required fiber, without a choice of
nullhomotopies on individual orbits. Thus $\pi_j D$ also extends by \cite[Theorem~6.6]{Mey}
to a homological functor on $\kkg$ preserving countable sums.
In particular, the class on which $D$ vanishes is localizing.

By \cite[Proposition~4.6 and Theorem~4.7]{MN} there is a triangle
\[
 \Sigma N\longrightarrow P\longrightarrow A\longrightarrow N
\]
with $P$ in the localizing subcategory generated by compact inductions
and $N$ zero in $\mathrm{KK}^H$ on restriction to each finite subgroup
$H$. Compact subgroups here are finite. Lemma~\ref{lem:ind} gives
$D(P)=0$. For $N$, Lemma~\ref{lem:kk} at each $H$ makes every term in
the finite-family source zero. Its target also vanishes: apply
Proposition~\ref{prop:vanish} to each finitely generated subgroup with
the restricted algebra, then use the dense union of their crossed
products and Lemma~\ref{lem:banach}. Thus $D(N)=0$. Exactness yields
$D(A)=0$ as required.
\end{proof}

\section{Change of coefficients and surgery assembly}
\label{sec:descent}

\subsection{Arbitrary groups and coefficient algebras}

\begin{proof}[Proof of Theorem~\ref{thm:banach} for complex coefficients]
Let $G$ be discrete and $A$ a complex $G$-$C^*$-algebra. Order the pairs
$(K,B)$ consisting of a countable subgroup $K\leq G$ and a separable
$K$-invariant $C^*$-subalgebra $B\subseteq A$ by inclusion in both entries.
These pairs form a filtered system. Indeed, one can prescribe countably many
elements of $G$ and $A$, generate a countable subgroup, and take the
$C^*$-algebra generated by the translates of the prescribed coefficients.

The map of orbit categories sends $K/H$ to $G/H$ and uses the same coset
representatives on morphisms. On transport categories it sends $kH$ to
$kH$ and extends arrows by zero, using the inclusion of coefficients.
These functors commute with the orbit maps and the scalar augmentations.
At the target we use $K/K\to G/G$ with the same inclusion on arrows.
Collapsing before or after inclusion gives the same functor, so we have
maps of assembly arrows.

On targets, $\ell^1(G,A)$ is the \emph{algebraic} filtered union of
$\ell^1(K,B)$. Each element has countable support, and its coefficients
can be put in a single such $B$. Projective $L$-theory commutes with
filtered unions. Indeed the idempotents, finite Poincar\'e complexes and
cobordisms, including the matrices witnessing their defining relations
and equivalences, use only finitely many ring elements. This gives the
assertion on all homotopy groups. Taking the fiber of the scalar
augmentation and inverting $2$ also commute with filtered colimits.

On sources use the simplicial replacement for the homotopy colimit over
$\Or_{\Fin}(G)$. In each degree every string of orbit maps is already
defined over a countable subgroup, by including the finitely many finite
stabilizers and representatives for all the arrows. Equalities of
representatives modulo a stabilizer are preserved and reflected by these
inclusions. For a fixed string starting at $G/H$, the term at a stage
containing it is $\mathcal E_B^K(K/H)$. The full subcategory on the
identity coset gives an equivalence, since every object is unitarily
isomorphic to that coset. These inclusions of one-object categories are
compatible with enlarging $(K,B)$ at this string. The endomorphism rings
on the coefficient and scalar sides are $\ell^1(H,B^+)$ and $\C H$,
whose filtered unions are $\ell^1(H,A^+)$ and $\C H$, respectively.
This proves the comparison degreewise. The face maps use the full
transport functors throughout, so no choice of coset isomorphisms is
required to respect the faces.

Realization commutes with colimits. Consequently $\asm_{G,A}$ is the
filtered colimit of the equivalences of Proposition~\ref{prop:countable}.
\end{proof}

\subsection{Realification}

\begin{proof}[Proof of Theorem~\ref{thm:banach} for real coefficients]
We apply the matrix argument of \cite[Proposition~5.3]{LN} to the entire
transport diagram.
Let $A$ be real and set $A_{\C}=A\otimes_{\R}\C$. Complexification $c$
acts by the coefficient inclusion. In the reverse direction send each
object of the complex transport category to two orthogonal copies of the
same object in the real additive category. On an arrow use
\[
 r(a+ib)=\begin{pmatrix}a&-b\\ b&a\end{pmatrix}.
\]
The real and imaginary parts belong to the real completed morphism space
since they are obtained coefficientwise using the isometric conjugation of
$A_{\C}^+$. The action commutes with conjugation. Hence convolution gives
matrix composition and the involution gives the transpose with the
entrywise involution. Applying the functor to idempotents and using the
canonical permutation of summands extends it to a duality-preserving
functor on the additive idempotent completions.
It commutes with orbit maps, including collapse to the terminal orbit,
and with augmentation to the ground field.

On the real category $rc$ is naturally the orthogonal double of the
identity. Orthogonal sum induces addition of maps of $L$-spectra.
The doubling is compatible with augmentation and collapse, so it
induces multiplication by $2$ on both sides of assembly, including on
the augmentation fibers. Writing $r_s$ for realification
on the source and $c_t$ for complexification on the target, a two-sided
inverse to $\asm_{G,A}$ is
\[
 \tfrac12\, r_s\,\asm_{G,A_{\C}}^{-1} c_t .
\]
\end{proof}

\subsection{The integral group ring}

\begin{proof}[Proof of Theorem~\ref{thm:fj}]
For $R=\Z,\R,\C$ put $F=\R,\R,\C$, respectively. Write
$D_{\mathcal F}(G,R)$ for the homotopy colimit of the algebraic
$\LQ$-diagram on $\Or_{\mathcal F}(G)$, and $D^1(G,F)$ for the source of
$\asm_{G,F}$ with the trivial action. Consider the diagram
\[
\begin{array}{ccccc}
D_{\VC}(G,R)&\xleftarrow{\ u\ }&D_{\Fin}(G,R)&
     \xrightarrow{\ v\ }&D^1(G,F)\\
\big\downarrow{\scriptstyle\alpha_{G,R}}&&&&
     \big\downarrow{\scriptstyle\asm_{G,F}}\\
\LQ(RG)&&\xrightarrow{\hspace{8mm}j\hspace{8mm}}&&\LL(\ell^1(G,F)).
\end{array}
\]
Here $j$ changes coefficients to $F$, passes to projective symmetric
theory and completes. For the decoration change use the inverse of the
natural localized equivalence from projective to ultimate quadratic theory.
Every arrow in this comparison is a natural transformation of functors
over the entire orbit category $\Or(G)$, including the terminal orbit
$G/G$: on each $G$-set $S$, the natural localized equivalence from
projective to ultimate quadratic $L$-theory of the algebraic transport
category is followed by extension of scalars to $F$, symmetrization,
and completion into $\mathcal E_F^G(S)$. (For the unital coefficient $F$,
splitting the extra unitization as $F\times F$ identifies the
augmentation fiber with the ordinary coefficient summand.) Taking
homotopy colimits over $\Or_{\Fin}(G)$ defines $v$, and naturality with
respect to collapse onto $G/G$ gives $j\alpha_{G,R}u=\asm_{G,F}v$ in the
homotopy category.

Both horizontal maps in the top row are equivalences.
For $u$ this is the relative assembly theorem after inverting $2$
\cite[\S2.3.5, Proposition~2.21]{LR}, \cite[Theorem~11.2(7)]{Luck}.
For $v$ it suffices to check each finite stabilizer $H$. The arrow
spaces at the identity coset have finite support automatically. The
decoration changes are equivalences after inverting $2$ by the
Rothenberg sequences \cite[Remark~1.40]{LR}, and over $F$
symmetrization is an equivalence
since $1/2\in F$. For $R=\Z$ the additional coefficient changes
\[
 \LQ(\Z H)\longrightarrow\LQ(\Q H)\longrightarrow\LQ(\R H)
\]
are equivalences by \cite[Propositions~22.33 and~22.34(i),(ii)]{Ran}
and \cite[\S5, diagram~(5.1)]{LS}. These are the maps induced by
extension of scalars, so the comparison is natural before taking
homotopy colimits. In particular there is no division by $|H|$.

The right vertical map is an equivalence by Theorem~\ref{thm:banach}.
It follows that $j\alpha_{G,R}$ is an equivalence. The composite
$(j\alpha_{G,R})^{-1}j$ is the asserted spectrum retraction.
For torsion-free $G$ the finite family has just the free orbit up to
isomorphism. Its automorphisms are right translations, and collapse of
its transport groupoid to a point is an equivalence natural in these
translations. The diagram is therefore equivalent to the constant
one with value $\LQ(R)$ over $BG^{\mathrm{op}}\simeq BG$.
The finite-family source is $BG_+\wedge\LQ(R)$, as claimed.
\end{proof}

\subsection{Normal invariants}

\begin{proof}[Proof of Corollary~\ref{cor:normal}]
Let $f\colon N\to M$ be the given degree-one homotopy equivalence.
Write $\pi=\pi_1(M)$ and let $P$ denote the integral periodic quadratic
surgery spectrum of $\Z$. The additive surgery normal invariant is
\[
 t(f)\in H_n(M;P\langle 1\rangle),
\]
where $P\langle 1\rangle$ is the $1$-connective cover. We use the group
law corresponding to direct sum of quadratic complexes
\cite[Proposition~1.1]{RanComp}. By \cite[Definition~18.1 and
Proposition~18.3]{Ran}, its assembly is zero in the homotopy decoration.
This uses the homotopy equivalence itself and requires no hypothesis on
its Whitehead torsion. Passing to the ultimate decoration identifies
the map with the composite of the connective-cover map, the map induced
by $M\to B\pi$, and periodic assembly from the trivial family
\cite[\S10]{HP}, \cite[\S7.3]{Luck}.

The first map is injective in degree $n$. Indeed $P/P\langle 1\rangle$
has no positive homotopy groups, so its homology on $M$ vanishes in
degree $n+1$ by the cellular spectral sequence. Here a closed topological
manifold has finite CW type (by West's theorem for compact absolute
neighborhood retracts; see \cite[Remark~24.23]{Ran}) and homology above
$n$ vanishes with all constant coefficients. Asphericity identifies $M$
with $B\pi$ up to homotopy. The group $\pi$ is torsion-free. Otherwise,
for some prime $p$, a covering $n$-manifold of $M$ would be a model of
$B(\Z/p)$, whose cohomology with $\Z/p$ coefficients is nonzero in
arbitrarily high degrees. The last map is therefore injective after
inverting $2$ by Theorem~\ref{thm:fj}. Thus $t(f)$ maps to zero after
localization, which means that some power of $2$ annihilates it.
\end{proof}

\section{Two tests of the hypotheses}

\paragraph{Why finite isotropy matters.}
Let $G=C_p$ for an odd prime $p$. The map from the trivial family to
the finite family for $\LL$ with complex coefficients fails to be
injective in degree one. Indeed $\LL_1(\C C_p)=0$, since the Fourier
transform gives a product of $p$ copies of $\C$ with their ordinary
involutions. But $H_1(BC_p;\LL(\C))$ contains $\Z/p$. To see this,
filter the infinite lens space by its finite even skeleta of dimension
at least two. Their cellular chains have one generator in each degree
and alternating differentials $p$ in even degrees and zero in odd
degrees. In the homological Atiyah--Hirzebruch spectral sequence the
term $(1,0)$ is $\Z/p$. It has no outgoing higher differential.
An incoming one would start at $(1+r,1-r)$ for $r\ge2$, where either
the coefficient degree is odd or the homological degree is positive
even. Both cases give zero. In total degree one the filtration-zero
term vanishes. Naturality therefore gives the same subgroup on every
such skeleton, and passage to the colimit proves the assertion.

\paragraph{Why the completion uses $1/2$.}
Even for $G=\Z^2$ the integral projective symmetric comparison
\[
 L_0(\C G)\longrightarrow L_0(\ell^1(G,\C))
\]
is not surjective. Compare the real reduced $C^*$-algebra example after
\cite[Corollary~5.7]{LN}. Fourier evaluation on the two-torus sends
a nonsingular Hermitian form to a form on a complex vector bundle.
Take the first Chern class of the underlying bundle modulo two.
This additive invariant vanishes on hyperbolic forms: the conjugate
dual of a complex vector bundle has the same first Chern class.
It therefore descends to the Witt group. Every class from $\C G$
has invariant zero because a Laurent polynomial ring over $\C$ is
factorial, so its invertible modules, in particular determinant lines,
are free. Conversely, pull a Hopf line projection back along a smooth
degree-one map from the torus to the sphere. The entries of the
projection have absolutely summable Fourier series by smoothness,
so its image with the standard positive form defines a class over
$\ell^1(G,\C)$ with nonzero invariant. Integral completed assembly
for the finite family factors through the indicated map because
the algebraic and completed diagrams agree on finite subgroups.
This obstruction concerns surjectivity after completion. It gives
no obstruction to integral injectivity into the group ring.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}